\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[margin=15mm]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Erdős Problem 339: A Short, Lean-Verified Proof by Averaging and the Optimal Exponential Rate},pdfauthor={C. M. Hong}}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\problem}[1]{\href{https://www.erdosproblems.com/339}{#1}}
\title[Erd\H{o}s Problem 339: Restricted Sumsets]{Erd\H{o}s Problem 339:\\ A Short, Lean-Verified Proof by Averaging\\ and the Optimal Exponential Rate}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{26 December 2026}

\newtheorem{theorem}{Theorem}

\makeatletter
\def\@settitle{\begin{center}\bfseries\MakeUppercase{\@title}\end{center}\vspace{-5pt}}
\makeatother
\newcommand{\mathlibversion}{\href{https://github.com/leanprover-community/mathlib4/tree/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf}{Mathlib v4.37.1}}
\newcommand{\leanarchive}{\href{https://doi.org/10.5281/zenodo.25666052}{\texttt{Erdos\_339\_Two\_Rates\_Lean.zip} (Zenodo)}}
\begin{document}
\begin{abstract}
We give a complete, unconditional, Lean-verified proof of \problem{Erd\H{o}s Problem 339} that yields a significantly stronger lower bound than the original proof by Hegyv\'ari, Hennecart and Plagne. An elementary averaging argument gives the density factor $1/r!$. For fixed $r\ge2$ we then prove that $|rA|\le(2^{r-1}-F_{r-1}+o(1))|r^\wedge A|$ uniformly over finite subsets of torsion-free abelian groups as $|A|\to\infty$, where $F_j$ is the $j$th Fibonacci number. The optimal asymptotic finite comparison factor has exponential base $2$. For infinite $A\subseteq\N$ the same bound holds for the ratio of counting functions, even at density zero. For bases of exact order $r$, the infimum $c_r$ of the restricted lower densities satisfies $\lim_{r\to\infty}c_r^{1/r}=1/2$.
\end{abstract}
\maketitle\vspace{-7pt}
\raggedbottom
\setlength{\abovedisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{3pt}
Write $rA$ for the sums of exactly $r$ elements of $A$, with repetition allowed, and $r^\wedge A$ for the sums of $r$ distinct elements. For $A\subseteq\N=\{0,1,\ldots\}$ put
\[
 U_r(N)=|rA\cap[0,N)|,\qquad R_r(N)=|r^\wedge A\cap[0,N)|.
\]
Erd\H{o}s and Graham asked whether $r^\wedge A$ has positive lower density when $rA$ contains every sufficiently large integer, and whether positive upper density passes from $rA$ to $r^\wedge A$~\cite{E}. Hegyv\'ari, Hennecart and Plagne~\cite{HHP} answered both questions. Their general lower-density factor is $r^{-r}\exp(-\pi\sqrt{2r/3})$~\cite[Theorem~4.8]{He}.

\begin{theorem}[Averaging]\label{fact}
Let $A\subseteq\N$ be infinite and $r\ge1$. For every $\varepsilon>0$ and all sufficiently large $N$,
\[
 U_r(N)\le (r!+\varepsilon)R_r(N).
\]
Consequently $d(r^\wedge A)\ge d(rA)/r!$ for both lower and upper asymptotic density $d$. In particular, if $rA$ is cofinite, then $\underline d(r^\wedge A)\ge 1/r!$.
\end{theorem}

\begin{proof}
Let $S_{j,t}$ consist of sums of $j$ distinct elements of $A$ and $t$ further elements of $A$ with no restrictions. Put $C_{j,t}(N)=|S_{j,t}\cap[0,N)|$. Thus $C_{0,r}=U_r$ and $C_{r,0}=R_r$. For the intermediate sumsets see~\cite{B}.

Fix $m\ge1$ and choose $X\subseteq A\cap[0,H]$ of size $m+r$, independently of $N$. For $0\le j<r$ put
\[
 B=S_{j,t}\cap[0,N),\qquad G=S_{j+1,t}\cap[0,N+H).
\]
For each $b\in B$ fix a representation and let $T_b$ be its $j$ distinguished summands. Every sum counted by $C_{j,t+1}(N)$ is $b+x$ for some $b\in B$ and $x\in A$. If $x\notin T_b$, the fixed representation puts $b+x$ in $G$. There are at most $j|B|$ excluded pairs, as in~\cite{P}. Hence
\[
 C_{j,t+1}(N)\le |G|+j|B|.
\]
Now count all pairs $(b,x)\in B\times X$ with $x\notin T_b$. Each $b$ admits at least $m$ choices, and $(b,x)\mapsto(b+x,x)$ injects these pairs into $G\times X$. Thus $m|B|\le(m+r)|G|$, giving
\[
 m C_{j,t+1}(N)\le (j+1)(m+r) C_{j+1,t}(N+H).
\]
Starting at $(j,t+1)=(0,r)$ and iterating $r$ times yields
\begin{equation}\label{finite}
 m^r U_r(N)\le (m+r)^r r!\,R_r(N+rH).
\end{equation}
Since $R_r(N+rH)\le R_r(N)+rH$, we have $U_r(N)\le(1+r/m)^r r!\,(R_r(N)+rH)$. Choose $m$ so large that $(1+r/m)^r r!<r!+\varepsilon$. With $m,X,H$ fixed, $R_r(N)\to\infty$ by fixing $r-1$ distinct terms and varying the last. This absorbs the additive error. Divide by $N$, take lower or upper limits, then let $\varepsilon\downarrow0$.

If $rA$ is cofinite, then $\underline d(r^\wedge A)\ge 1/r!>0$.
\textbf{This answers Erd\H{o}s Problem 339 in the affirmative.}
\end{proof}

\medskip\subhead{The finite question.}In the discussion of Problem 339, Hunter~\cite{Hunter} asked whether $|r^\wedge A|\gg_r|rA|$ for every finite set of integers with $|A|\ge r$. The same proof answers yes. Translate $A$ so its minimum is zero and take $N>r\max A$. Since $j\le r-1$, even $m+r-1$ choices in $X$ suffice. For $1\le m\le |A|-r+1$ we get
\[
 m^r |rA|\le (m+r-1)^r r!\,|r^\wedge A|.
\]
In particular, $m=1$ gives the explicit answer
\[
 |rA|\le r^r r!\,|r^\wedge A|\qquad(|A|\ge r).
\]
Taking $m=|A|-r+1$ instead gives the factor $r!+o(1)$ as $|A|\to\infty$. Theorem~\ref{main} improves this to an exponential factor without any small-doubling assumption.

\newpage
\section*{Counting sums by their supports}
Theorem~\ref{fact} answers Problem 339. To improve the factorial bound, we record a sum by the set of its distinct summands and the number of times each occurs. We use the same argument for a full finite sumset and for an initial segment of an infinite one.

\subhead{Choosing representatives.}Fix $r\ge2$ and $A\subseteq\N$. For each sum $n$ under consideration choose a multiset $M$ of $r$ elements of $A$ representing $n$ that maximizes
\[
 W(M)=\sum_{a\in M}3^a,
\]
counting multiplicity. There are only finitely many choices. Every submultiset maximizes the weight for its own size and sum, since a better replacement would improve $M$. This is a weighted version of the choice of representatives in~\cite{NR}.

\smallskip\noindent\textit{Recording the support.}
Let $S=\{a_1<\cdots<a_k\}$ be the support of $M$. Keep one copy of each summand. The resulting set maximizes weight for the pair $(k,s)$, where $s=\sum_{a\in S}a$. It is uniquely determined by this pair, since distinct sets have distinct ternary weights. Thus $n$ is determined by the following data.
\[
 s\in k^\wedge A,\qquad (m_1,\ldots,m_k),\qquad m_i\ge1,\quad m_1+\cdots+m_k=r,
\]
where $m_i$ is the multiplicity of $a_i$. Indeed, the list gives $k$, the pair $(k,s)$ recovers $S$, and $n=\sum m_i a_i$. For a fixed list there are at most $|k^\wedge A|$ possibilities if $A$ is finite. For $n<N$ there are at most $R_k(N)$, since $s\le n$. There are $2^{r-1}$ lists, obtained by inserting cuts in the $r-1$ gaps between $r$ units.

\smallskip\noindent\textit{Repeated supports.}
Take any finite collection of maximizing $r$-term representations over $A\subseteq\N$. For $1\le k\le r/2$, keep only representations with $k$ distinct summands, each used at least twice. Let $T_k$ consist of their support sums. Write $S_s$ for the unique such support of sum $s\in T_k$. Two copies of $S_s$ form a maximizing submultiset. Thus for $u,v,w\in T_k$ with $u+w=2v$, comparison with the multiset sum of $S_u$ and $S_w$ gives
\begin{equation}\label{peak}
 W(S_u)+W(S_w)\le 2W(S_v).
\end{equation}
In particular $\lambda(s)=\max S_s$ satisfies $\lambda(u),\lambda(w)\le\lambda(v)$, since
$2W(S_v)\le2\sum_{i=0}^{\lambda(v)}3^i<3^{\lambda(v)+1}$.

The consequence we need is that for every fixed $K\ge1$,
\begin{equation}\label{small}
 |T_k+T_k|\le K|T_k|\quad\Longrightarrow\quad |T_k|\le C(k,K).
\end{equation}
The appendix proves this directly by graph regularity. A short alternative uses Solymosi's theorem~\cite{S} for the complete graph. Along a nonconstant arithmetic progression in $T_k$, consecutive interior maxima agree by the preceding inequalities. Discard the two endpoints and remove the common maximum from every remaining support. The sums decrease equally and~\eqref{peak} persists. Starting with $2k+2$ terms would leave two empty supports with different sums. Hence $T_k$ contains no such progression, giving~\eqref{small}.

\smallskip\noindent\textit{Counting compositions.}
Let $F_0=0$, $F_1=1$, $F_{j+2}=F_{j+1}+F_j$. Exactly $F_{r-1}$ compositions of $r$ have all parts at least two. There is one each for $r=2,3$. For $r\ge4$, remove an initial two or decrease a larger first part by one. These two reversible operations give the Fibonacci recurrence. Each such list contributes at most $|T_k|$ sums, where $k$ is its length. The remaining lists number
\begin{equation}\label{Dr}
 D_r=2^{r-1}-F_{r-1}.
\end{equation}
For $r=2,3,4,5,6$ the values of $D_r$ are $1,3,6,13,27$, respectively.

\section*{Two reductions for finite sets}
\subhead{An integer model.}Let $A$ be a finite nonempty subset of a torsion-free abelian group.
We use the standard Freiman reduction~\cite[Lemma~5.25]{TV}. The subgroup generated by $A$ is finitely generated and torsion-free, hence free abelian. There is a homomorphism into $\Z$ injective on $A\cup rA$. Indeed, consider the finitely many nonzero differences of elements of this union. Starting with the zero homomorphism $f$, whenever $f$ vanishes on the next difference, choose a coordinate $g$ nonzero there. Replace $f$ by $tf+g$. Each previously separated difference forbids at most one integer $t$.

The resulting map preserves $|A|$, $|rA|$ and $|r^\wedge A|$. Injectivity on $A$ preserves distinctness, and injectivity on $rA$ preserves equality and inequality of sums. This also transfers the finite factorial estimate on page~1. Translate the image so $\min A=0$. For $|A|\ge r$ write $n=|A|$, $U=|rA|$ and $R_k=|k^\wedge A|$.

\smallskip\noindent\textit{Padding with the whole set.}
For each $b\in k^\wedge A$ choose one representing $k$-set. Exactly $n-k$ elements $x\in A$ lie outside it. For each of these choices $b+x\in(k+1)^\wedge A$, and $(b+x,x)$ recovers $b$. Thus
\begin{equation}\label{fullpad}
 (n-k)R_k\le nR_{k+1}\qquad(1\le k<r).
\end{equation}
Iterating and enlarging the product by factors at least one gives
\begin{equation}\label{product}
 R_k\le \rho_{n,r}R_r,\qquad \rho_{n,r}=\prod_{j=1}^{r-1}\frac{n}{n-j}\longrightarrow 1.
\end{equation}
More precisely, $n(\rho_{n,r}-1)\to r(r-1)/2$. This follows by induction from
$n(\rho_{n,r+1}-1)=\frac{n}{n-r}\bigl(n(\rho_{n,r}-1)+r\bigr)$.

\newpage
\section*{The finite comparison and its exponential rate}
\begin{theorem}[Uniform finite comparison]\label{main}
Fix $r\ge2$. For every $\varepsilon>0$ there is an $L=L(r,\varepsilon)$ such that for every torsion-free abelian group $G$ and every finite set $A\subseteq G$ with $|A|\ge L$,
\[
 |rA|\le (D_r+\varepsilon)|r^\wedge A|.
\]
\end{theorem}
\begin{proof}
Use the integer model and notation of page~2.
Choose a maximizing representation of each sum in $rA$. For every $T_k$ defined on page~2, $T_k+T_k\subseteq rA$ by adding $r-2k$ zeros. Fix an integer $m\ge1$. Either $m|T_k|<|T_k+T_k|$ or~\eqref{small} applies with $K=m$. Thus $m|T_k|\le U+C_{r,m}$ with $C_{r,m}=m\max_{1\le k\le r/2}C(k,m)$. Using~\eqref{product} on the $D_r$ lists with a part equal to one, we get
\begin{equation}\label{prelimit}
 mU\le mD_r\rho_{n,r}R_r+F_{r-1}(U+C_{r,m}).
\end{equation}
Since $0\in A$, we have $A\subseteq rA$ and $U\ge n$. Also $R_r\ge1$ since $n\ge r$. Thus for $n\ge F_{r-1}C_{r,m}$ and $m>F_{r-1}+1$,
\[
 \frac{U}{R_r}\le \frac{mD_r\rho_{n,r}}{m-F_{r-1}-1}.
\]
Choose $m$ so the right side with $\rho_{n,r}$ replaced by $1$ is below $D_r+\varepsilon$, then take $n$ sufficiently large. Neither choice depends on $G$.
\end{proof}

Hunter~\cite{Hunter} observed that the finite ratio can grow exponentially with $r$. To specify the order of limits, let $M_r$ be the infimum of all $C\ge0$ for which $|rA|\le C|r^\wedge A|$ holds for all sufficiently large finite sets $A\subseteq\Z$. The threshold may depend on $r$ and $C$. The integer model gives the same constant uniformly over torsion-free abelian groups.

\begin{theorem}[Optimal finite rate]\label{finrate}
For $r\ge2$,
\[
 \frac{\binom{2r-2}{r-1}}{r\,2^r}\le M_r\le D_r,\qquad
 \lim_{r\to\infty}M_r^{1/r}=2.
\]
\end{theorem}
\begin{proof}
The upper bound follows from Theorem~\ref{main}. For the lower bound take the standard unit vectors $e_1,\ldots,e_r$ of $\Z^r$. For each $n\ge1$ put
\[
 A_n=\{(t,0):0\le t<n,\ t\in\Z\}\ \cup\ \{(0,e_i):1\le i\le r\}\ \subseteq\Z\times\Z^r.
\]
Choose one point of the interval and $r-1$ unit vectors with repetitions allowed. The first coordinate records the chosen point and the other coordinates record all multiplicities. Counting the possible multiplicity lists by stars and bars gives at least $n\binom{2r-2}{r-1}$ different sums. In a restricted sum the first coordinate lies in $[0,rn)$ and all remaining coordinates are binary. Hence $|r^\wedge A_n|\le rn\,2^r$. Since $|A_n|\ge n$ and $n$ is arbitrary, the integer model proves the lower bound.

The estimate $\binom{2k}{k}\ge4^k/(2\sqrt k)$ proved on page~4 gives $4^r\le64r^3M_r^2$. Taking $r$th roots and using $M_r\le2^{r-1}$ proves the limit.
\end{proof}

\subhead{Question.}The bounds give $2\le 2^r/M_r\le8r^{3/2}$. What is the order of this ratio? In particular, is $M_r=o(2^r)$?

\section*{The infinite counting comparison}
\begin{theorem}[Initial segments]\label{infinite}
Let $A\subseteq\N$ be infinite and $r\ge2$. Even when $rA$ has density zero,
\[
 \limsup_{N\to\infty}\frac{U_r(N)}{R_r(N)}\le D_r,\qquad
 d(r^\wedge A)\ge D_r^{-1}d(rA)\quad(d=\underline d,\overline d).
\]
\end{theorem}
\begin{proof}
Use maximizing representations only for sums below $N$ and fix $a\in A$. Every $s\in T_k$ satisfies $2s<N$. Hence $T_k+T_k+(r-2k)a$ lies in $rA$ below $N+ra$. For each fixed integer $m\ge1$, the same argument gives $m|T_k|\le U_r(N)+O_{A,r,m}(1)$.

Choose $H$ and a set $X\subseteq A\cap[0,H]$ of $m+r$ elements, independently of $N$. For each $b$ counted by $R_k(N)$ fix a representation. At least $m$ choices $x\in X$ avoid its summands. The pairs $(b+x,x)$ are distinct, so for $k<r$
\begin{equation}\label{pad}
 mR_k(N)\le(m+r)R_{k+1}(N+H)\le(m+r)(R_{k+1}(N)+H).
\end{equation}

Padding with $r-j$ copies of $a$ gives $R_j(N)\le U_r(N)+ra$ for $j\le r$. In~\eqref{pad} bound the excess term $rR_{j+1}(N)$ by $r(U_r(N)+ra)$ and iterate. With $m$ and $X$ fixed this yields
\begin{equation}\label{iter}
 mR_j(N)\le mR_r(N)+r^2U_r(N)+O(1).
\end{equation}
Summing over the two classes of compositions now gives
\[
 mU_r(N)\le mD_rR_r(N)+(r^2D_r+F_{r-1})U_r(N)+O(1).
\]
Divide by $mU_r(N)$, let $N\to\infty$, then let $m\to\infty$. Since $U_r(N)\to\infty$, the lower limit of $R_r(N)/U_r(N)$ is at least $1/D_r$. Take reciprocals and argue as in Theorem~\ref{fact} for the densities.
\end{proof}

\newpage
\section*{The optimal exponential rate for bases}
A set $A\subseteq\N$ has exact order $r$ if $r$ is the least positive integer for which $rA$ is cofinite. Put
\[
 c_r=\inf\{\,\underline d(r^\wedge A): A\subseteq\N\text{ has exact order }r\,\}.
\]
\begin{theorem}[Optimal rate]\label{rate}
We have $c_r\ge1/D_r$ for $r\ge2$ and $c_r\le1024\,r^{5/2}2^{-r}$ for $r\ge10$. Consequently
\[
 \lim_{r\to\infty} c_r^{1/r}=\tfrac12.
\]
\end{theorem}
\begin{proof}
The lower bound follows from Theorem~\ref{infinite}, since $rA$ has density one for a basis of order $r$.

\noindent\textit{A short cyclic basis.} For $r\ge10$ put $\ell=\lfloor\log_2 r\rfloor+2$, $k=r-\ell-1$ and $M=\binom{2k}{k}$. By Bertrand's postulate choose a prime $M/2<p\le M$. Then $k<p$, since $2k\le M$. Choose $k+1$ independent uniform elements $g_i$ of $\Z/p\Z$. Map each multiset of $k$ indices to the sum of its entries' $g_i$ values. There are $M$ inputs by stars and bars. Distinct inputs have a different multiplicity in some coordinate, with nonzero difference modulo $p$. Conditioning on the other coordinates shows that the two sums coincide with probability $1/p$. The expected number of ordered collisions, including the diagonal, is
\[
 M+M(M-1)/p\le2M^2/p.
\]
For a choice with at most this many collisions, Cauchy--Schwarz gives an image of size at least $p/2$. If a set $D$ misses a fraction $\delta$ of the group, averaging over $b$ shows that some $D\cup(D+b)$ misses at most $\delta^2$. Adjoin $b$ to the generators and repeat $\ell$ times. After $\ell$ steps the missed fraction is at most $2^{-2^\ell}$. As $2^\ell>2r>2k$, we have $p\le4^k<2^{2^\ell}$, so no residue is missed. Thus at most $r$ generators suffice to represent every residue with at most $r-1$ terms.

\smallskip\noindent\textit{Forcing the exact order.} For a related passage from cyclic bases to asymptotic bases in the deletion problem, see Jia and Shen~\cite[\S2, Lemma~1]{JS}. Here we prescribe the order while controlling the number of exceptional elements. Take nonnegative representatives of the generators, adjoin $1$ and call the set $J$. Let $d\le r-1$ be the least number of terms sufficient for every residue modulo $p$, allowing shorter sums. Put $m=r-d$, $q=mp$ and
\[
 G=\{mj:j\in J\}\cup\{1\},\qquad A=q\N\cup G.
\]
Modulo $q$, first use the remainder modulo $m$ in ones, then represent the quotient modulo $p$ using $d$ or fewer generators from $J$, scaled by $m$. At most $r-1$ terms suffice. One multiple of $q$ completes every large target, with zero padding. If $i<r$ terms sufficed eventually, each residue $m-1+mn$ could be represented with fewer than $i$ terms from $G$, since $G$ is finite. Write this sum using $u$ ones and $t$ scaled terms. Then $u=m-1+mb$ for some $b\ge0$. Remove $m-1$ ones, group the rest in batches of $m$, and divide by $m$. Since $1\in J$, we obtain a representation of $n$ modulo $p$ with $b+t\le u+t-(m-1)\le d-1$ terms from $J$. This contradicts minimality.

A distinct sum reduces modulo $q$ to a subset sum of $G$. Since $|G|\le r+2$ and $q=mp\ge p$,
\[
 c_r\le\underline d(r^\wedge A)\le 2^{|G|}/q\le 2^{r+2}/p.
\]
Induction from $k=1$ using $(k+1)\binom{2k+2}{k+1}=2(2k+1)\binom{2k}{k}$ gives $4^k\le2\sqrt{k}\,M$. Since $2^{\ell+1}\le8r$,
\[
 2^rc_r\le 8\cdot4^r/M\le16\sqrt k\,4^{\ell+1}\le16\sqrt r\,(8r)^2=1024\,r^{5/2}.
\]
Taking $r$th roots and using $c_r\ge1/D_r\ge2^{-r}$ gives the limit.
\end{proof}

\section*{Examples and the remaining gap}
\subhead{Equality of ordinary and restricted densities.}For $r=2$, Theorem~\ref{infinite} and inclusion give $d(2^\wedge A)=d(2A)$. See~\cite[Theorem~4.9 and Remark~4.11]{He} for the earlier finite two-summand estimates. For any $r\ge3$ take $A=r\N\cup\{1\}$. For $n=rq+j$, $0\le j<r$, use $rq$, $j$ ones and $r-j-1$ zeros. Thus $rA=\N$. Distinct sums use at most one~$1$, so only the residues $0,1$ occur. Both are eventually filled, since a sufficiently large multiple of $r$ is a sum of any fixed positive number of distinct multiples of $r$. Hence $d(r^\wedge A)=2/r$. The order is exactly $r$, since $r-1$ terms cannot represent large integers of residue $r-1$.

\subhead{The size of the gap.}The explicit upper bound $1024\,r^{5/2}2^{-r}$ first falls below $1$ at $r=21$ and first improves on the example $2/r$ at $r=26$. Indeed, after squaring, the two tests are $2^{20}r^5<4^r$ and $2^{20}r^7<4^{r+1}$. Both ratios decrease for $r\ge10$ since $(11/10)^7<4$. The bounds in Theorem~\ref{rate} still differ by a factor of order $r^{5/2}$. Can that factor be reduced? Even for $r=3$ the arguments here give only $1/3\le c_3\le2/3$.

\newpage
\section*{Appendix. A direct proof of the small-doubling estimate}
For completeness we prove~\eqref{small} by graph regularity, as in the Lean formalization. The key point is that the ordering of the support maxima forces many of them to coincide.

\begin{proof}[Proof of \eqref{small}]
Put $T=T_k$ and $n=|T|$. Assume $|T+T|\le Kn$ for an integer $K\ge1$ (round up if necessary). We argue by induction on $k$, allowing a common offset $s=\sum_{x\in S_s}x+a$. When $k=0$ there is at most one sum. Otherwise suppose $n>0$. Ruzsa's triangle inequality gives $|T-T|\le |T+T|^2/n\le K^2n$. Form the bipartite graph on disjoint copies of $T$ and $T+T$ with the $n^2$ edges
\[
 (y,y+t),\qquad y,t\in T.
\]
Give this edge colour $x=y-t$ and label $\lambda(t)=\max S_t$. Each colour is a matching, with edges $(x+t,x+2t)$. A cross edge from $x+u$ to $x+2v$ requires $2v-u\in T$, so~\eqref{peak} gives $\lambda(u)\le\lambda(v)$.

Put $L=K^2+K+1$, $\eta=1/(100L^2)$ and $v_0=|V|\le Ln$. For sufficiently large $n$, Szemer\'edi's regularity lemma gives a partition into $q=O_\eta(1)$ parts. Discard at most $2\eta v_0^2$ edges so that each retained edge joins distinct parts forming an $\eta/8$-regular pair of original density at least $\eta/4$.\footnote{Use an equitable partition with at least $\lceil4/\eta\rceil$ parts and regularity parameter $\eta/8$. The discarded-edge estimate is Mathlib's \texttt{regularityReduced\_edges\_card\_aux}.}

Let $f$ be the greatest multiplicity of a label in a single colour. Fix a colour. In a part $U$, at most $\eta|U|/8+f$ left endpoints of retained edges of this colour have fewer than $\eta|U|/8$ strictly higher labels there. Indeed, consider the lowest label among these exceptional endpoints. There are at most $f$ ties. The analogous bound holds on the right for strictly lower labels.

Every retained edge meets at least one of these exceptions. Otherwise the higher left endpoints and lower right endpoints in its two parts are large enough for regularity to give a cross edge in the original graph. This contradicts the label ordering. Summing over parts and at most $Ln$ colours gives
\[
 n^2\le2\eta v_0^2+2Ln\bigl(v_0\eta/8+qf\bigr).
\]
It follows that $f\gg_K n$. In one colour these $f$ edges correspond to distinct $t$ with a common maximum. Their set $T'$ has $|T'+T'|\le Kn\ll_K|T'|$. Remove the common maximum from the supports and add it to the offset. Inequality~\eqref{peak} survives, so induction bounds $|T'|$ and hence $n$.
\end{proof}

\par\smallskip\noindent{\footnotesize\textbf{Formal verification.} \leanarchive{}. Lean 4.37.1 and \mathlibversion{} verify Theorems~1--5, including the integer model, finite padding and its first-order asymptotic, both exponential rates, the density examples and both crossover thresholds. The file \texttt{Verified339.lean} collects the statements. Lean kernel replay and Nanoda checked the export with only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Source ID \texttt{8b0d7a0da5c8a27c}.\par}
\par\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} 
The author directed and reviewed the work and takes full responsibility for it. Tools from Orchestration AI, Anthropic, OpenAI and Orly AI assisted with proofs, literature searches, computation and drafting.\par}

\end{document}